%% file: paper.tex
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.06in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype,xcolor}
\definecolor{ink}{HTML}{184C62}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\hypersetup{pdftitle={When Do Repeated Measurements Match Exact Observations?},pdfauthor={Ryan Saklad}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\sgnset}{\{-1,1\}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\inn}[2]{\langle#1,#2\rangle}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ex}{\mathrm{ex}}
\newcommand{\rep}{\mathrm{rep}}
\allowdisplaybreaks[1]
\title{\vspace{-2.3em}When Do Repeated Measurements\\Match Exact Observations?}
\author{Ryan Saklad}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
A random design selects some entries of a bounded population.
How many independent readings of each selected entry suffice to match
the minimax squared error of observing it exactly?
If each entry has inclusion probability at most \(p<1\), then \(k\)
readings cost at most a factor \(\max\{1,1/[k(1-p)]\}\) for estimating
the mean.  This factor is sharp over designs.  In particular, two readings
suffice at half coverage.  More generally, if \(a_k\) is the probability
that an entry receives exactly \(k\) readings, the sharp universal factor
for a common count law is the least \(C\ge1\) with
\(\sum_{k>0:a_k>0}a_k/(Ck-1)\le a_0\), or infinity if none exists.
We give a finite counterexample to every smaller factor.
For a fixed common count law with finite sharp factor above one,
the risk ratio can approach that factor only as the population size
tends to infinity.
The comparison holds for unrestricted and linear estimation separately,
even for unbounded readings with second moments at most one.
For draw-dependent linear targets, each entry's count law is weighted
by its squared target coefficient in each draw.
For sign readings with a fixed nonnegative pairwise
correlation within each site, the sharp formula uses the classical
effective sample size, even for estimators using the full record.
We also treat general positive definite covariance bounds.
\end{abstract}

\section{What is the cost of measuring a sample?}

Suppose a benchmark has a fixed list of questions.  Each question
has an unknown probability of a correct answer.  The target is the
average of those probabilities.  A test selects some of the questions.
In an ideal experiment we learn the exact probabilities on the selected
questions.  In a real test we see only the outcomes of independent
attempts.  How much worse can that be?

There is a simple answer when each question has at most a half chance
of being selected.  Two attempts on each selected question suffice to
match the best worst-case mean squared error in the ideal experiment.
One way to do this is to run an exact-data procedure twice.  First feed
it the zeroes and ones from the first attempts as if they were the true
probabilities.  Then do the same with the second attempts.  Report the
average of the two estimates.  The procedure may be nonlinear and
may use the entire sampling design.

The equality concerns worst-case error over the population.
For a particular question, two outcomes can tell us very little about
its success probability.  A census presents the opposite extreme.
Exact observations determine the average perfectly, while any finite
number of attempts leaves uncertainty.

\paragraph{Why equality is possible.}
Consider one hypothetical outcome on every question, including the
unselected ones.  On this binary population the exact procedure must
predict the average of \emph{all} outcomes.  Randomness in the omitted
outcomes adds error to that prediction.  In the actual problem we
only want the average of the probabilities.  The omitted outcomes
do not contribute to this target.  The comparison turns on whether the
variance from the omitted outcomes covers the variance that remains
after averaging the observations.  Only the part of the estimate that
varies with one question at a time can correlate with the target.

\paragraph{How the repeats are distributed matters.}
Consider two designs for estimating a population mean.
In each row of Table~\ref{tab:counts}, every site has the indicated
probabilities of receiving zero, one, two or four readings.  The two
rows agree on the fraction covered in expectation and on the expected
number of readings.  Their best possible guarantees differ.
The last column gives the supremum of the ratio of minimax risks over
finite population sizes and all joint designs with those marginal counts.

\begin{table}[ht]
\centering
\caption{Both plans cover \(60\%\) of the population in expectation and
spend \(1.8\) readings per site.  The joint distribution of the counts
can be arbitrary.}
\label{tab:counts}
\begin{tabular}{@{}lccccr@{}}
\toprule
&\multicolumn{4}{c}{Probability of each count}&\\
\cmidrule(lr){2-5}
Plan & \(0\) & \(1\) & \(2\) & \(4\) & Sharp factor\\
\midrule
Two or four when selected & \(0.4\) & \(0\) & \(0.3\) & \(0.3\) & \(1\)\\
One or four when selected & \(0.4\) & \(0.2\) & \(0\) & \(0.4\) & \(1+\sqrt{6}/4\)\\
\bottomrule
\end{tabular}
\end{table}

We give the general result first, followed by a short proof for whole
records, a proof for unequal counts, and a finite construction showing
sharpness.  A further shrinkage step gives a strict quantitative
improvement at fixed population size.

\paragraph{Does effective sample size tell the whole story?}
Positive correlation between attempts reduces the precision of their average.
The full sequence could nevertheless be much more informative than
its average.  For a fixed common pairwise correlation, we show that
the usual adjustment for the variance of the average gives the sharp
universal comparison even against procedures that see the entire
sequence.  This requires a family of response laws that is difficult
at every prefix length, since the design may vary the number of
attempts.  We then examine ordered readings, where the best linear
average need not weight all the attempts equally.

\section{The experiments and the sharp comparison}
\label{sec:model}

There are \(N\ge1\) sites with unknown means \(x\in[-1,1]^N\).
A draw \(\omega\) from a known finite probability space is observed.
Its law is independent of every unknown quantity.  Discard draws of
probability zero.  The draw specifies integer counts \(n_{\omega j}\ge0\)
and a target
\[
 A_\omega=\{j:n_{\omega j}>0\},\qquad
 T_\omega(x)=B_\omega x=\sum_{j=1}^N b_{\omega j}x_j .
\]
For the population mean \(b_{\omega j}=1/N\).  We allow real vector
coefficients and loss \(\norm{\widehat T-T_\omega(x)}_\omega^2\)
defined by a known positive semidefinite quadratic form in each draw.
For a singular form, all moment calculations on outputs and targets
are understood after projecting away its nullspace.
For a scalar with the usual squared loss,
\(\norm{b_{\omega j}}_\omega^2=b_{\omega j}^2\).
Rescaling success probabilities by \(x_j=2p_j-1\) gives the signed
version of the opening example.  In the unrestricted class both
squared risks for the mean scale by the same factor of four.  Linear
rules below use the signed coordinates.

\begin{itemize}
\item In the \emph{exact experiment}, the data are the values
\(x_j\) for \(j\in A_\omega\).
\item In the \emph{repeated experiment}, the data at site \(j\)
are \(n_{\omega j}\) independent draws from an unknown law \(P_j\)
of mean \(x_j\) and second moment at most one.  Draws at different
sites are independent, and all readings are independent of the design.
The laws are fixed before \(\omega\) is drawn.
\end{itemize}

For the second experiment take any class of these laws containing
every family of independent sign laws with means \(x\).  Examples
include signs alone, all readings in \([-1,1]\), and the full
second-moment class.  The bound on the second moment of the
\emph{reading} matters.  It forces its variance to be at most \(1-x_j^2\).

Write \(R_{\ex}\) and \(R_{\rep}\) for the infima over rules of their
worst expected losses.  The expectation includes the design, and the
supremum is over the cube or the chosen family of laws respectively.
A rule can depend on \(\omega\).  We consider measurable deterministic
rules, allowing infinite risk.  On discrete data all functions are allowed.
In the \emph{linear} class the output in each draw is a linear function
of the observations, with coefficients that may depend on \(\omega\).
The comparisons below apply with both risks taken in the same class.

\paragraph{What the design reveals about a target.}
For each site let \(w_j=\E_\omega\norm{b_{\omega j}}_\omega^2\).
A site with \(w_j=0\) needs no restriction.
For each remaining site define its count profile
\begin{equation}\label{eq:profile}
 a_{jk}=\frac{\E_\omega\big[\norm{b_{\omega j}}_\omega^2
                  \ind\{n_{\omega j}=k\}\big]}{w_j},
 \qquad k=0,1,\ldots .
\end{equation}
This is a probability vector with finite support.  For the mean with
ordinary squared loss it is just the distribution of the number of
readings at \(j\).
For any such probability vector \(a\) and finite \(C\ge1\), write
\begin{equation}\label{eq:test}
 H_a(C)=\sum_{\substack{k\ge1\\a_k>0}}\frac{a_k}{Ck-1}.
 \qquad\text{The comparison condition is}\qquad H_a(C)\le a_0.
\end{equation}
A positive numerator over zero gives \(+\infty\).
Write \(a^{(j)}=(a_{jk})_{k\ge0}\) for site \(j\)'s profile.
Define \(C(a)\) as the least \(C\ge1\) satisfying \eqref{eq:test},
or \(+\infty\) if none exists.  If \(a_0=0\) no finite \(C\)
works.  If \(a_0>0\), either \(C(a)=1\) or it is the unique root
of \(H_a(C)=a_0\) above one, by monotonicity and continuity on
\((1,\infty)\).

\begin{theorem}[Transfer of exact guarantees]\label{thm:transfer}
Let \(1\le C<\infty\) satisfy \eqref{eq:test} for each relevant
site's profile.  Then
\begin{equation}\label{eq:ratio}
 R_{\ex}\le R_{\rep}\le C R_{\ex}.
\end{equation}
In fact, from any exact rule whose risk on every sign population
is at most \(r\), one obtains a continuous rule on the readings
of risk at most \(Cr\) throughout the second-moment class.
The construction preserves linearity.
For \(C=1\) the two experiments have exactly the same attainable
worst-case risk bounds.
\end{theorem}

\begin{theorem}[Sharpness for a prescribed profile]\label{thm:sharp}
Fix a finitely supported count law \(a\).
For every \(0\le C<C(a)\) there is a finite design for the
population mean with count law \(a\) at \emph{each} site and a
linear exact rule of worst risk at most \(E\) such that
\[
  R_{\rep}> CE
\]
even for unrestricted rules tested only on independent sign readings.
Thus \(C(a)\) is the smallest universal factor, for unrestricted and
for linear estimation.  The frequencies in the construction are exact
even when they are irrational.
\end{theorem}

When all the \(w_j\) vanish, zero is optimal in either experiment.
When there are several distinct profiles, Theorem~\ref{thm:transfer}
gives their largest individual factor.  The sharpness assertion
concerns designs with a common profile.

\begin{corollary}[Equal numbers of readings]\label{cor:common}
Suppose every selected site receives \(k\ge1\) readings.
If \(\rho=\max_{j:w_j>0}(1-a_{j0})<1\), the sharp universal factor is
\[
 \max\left\{1,\frac{1}{k(1-\rho)}\right\}.
\]
In particular, \(k\ge 1/(1-\rho)\) guarantees equality of minimax risks.
\end{corollary}
\begin{proof}
At a site of weighted inclusion probability \(p>0\),
\eqref{eq:test} reduces to \(p/(Ck-1)\le1-p\), or
\(Ck(1-p)\ge1\).  At \(p=0\) the condition is automatic.
Theorem~\ref{thm:sharp} applies to the common probability \(\rho\).
\end{proof}

For the first row in Table~\ref{tab:counts},
\(H_a(1)=0.3+0.3/3=0.4\).
For the second, setting \(0.2/(C-1)+0.4/(4C-1)=0.4\)
gives the displayed root above one.

\paragraph{Targets that depend on the draw.}
If the target is the mean over a held-out set disjoint from the
sample, every relevant site has \(a_{j0}=1\).  Even a single reading
suffices for equality.  Conversely, a target that asks only for the
mean of the selected sites can have zero exact error despite very
small marginal inclusion probabilities.  The weight in
\eqref{eq:profile} distinguishes these cases.

\paragraph{Repeated runs under randomized assignment.}
Index the sites by unit and treatment arm, and suppose a randomized
assignment reveals one arm per unit.  For a fixed contrast, if each
arm has marginal probability \(1/2\), two independent readings of the
assigned response suffice.  The assignments may be dependent across
units.  This transfers the exact-data minimax guarantees for fair
assignment in \cite[Theorem~1]{hull2026} and
\cite[Theorems 2.2--2.3]{sudijono2026} when fresh independent runs
under a fixed condition are possible.  Reobserving one realized
response would not provide these data.

\section{Averaging the outputs of an existing procedure}
\label{sec:records}

In many applications every selected site in a draw has the same count
\(k_\omega\ge1\).  One can then apply an existing procedure to
\(k_\omega\) independent records.  This avoids fitting a new rule or
evaluating a polynomial with many terms.

\begin{proposition}[Whole records]\label{prop:records}
Suppose \(n_{\omega j}=k_\omega\) on \(A_\omega\) and
\eqref{eq:test} holds at every relevant site.  Let \(Y\) be an
independent draw of one reading from \emph{each} site.  For any
measurable rule \(Q_\omega\) with square-integrable output on
\(Y_{A_\omega}\), let \(\widehat T_\omega\) be the average of its
outputs on \(k_\omega\) fresh records on \(A_\omega\).  Then
\begin{equation}\label{eq:records}
 \E\norm{\widehat T_\omega-T_\omega(x)}_\omega^2
 \le C\E\norm{Q_\omega(Y_{A_\omega})-T_\omega(Y)}_\omega^2 .
\end{equation}
This comparison only requires finite second moments.  In particular,
if readings lie in the cube, any uniform risk bound for the exact
rule on the cube transfers with factor \(C\).
\end{proposition}

\begin{proof}
Fix the draw and abbreviate
\[
 F=Q_\omega(Y_{A_\omega}),\quad T=T_\omega(Y),\quad
 T_o=\sum_{j\in A_\omega} b_{\omega j}Y_j .
\]
Write \(\Var U=\E\norm{U-\E U}_\omega^2\) within this draw.
Put \(v=\Var F\), \(t=\Var T\), \(t_o=\Var T_o\) and
\(D=\norm{\E F-\E T}_\omega^2\).
Independence of the unobserved readings gives
\[
 c=\E\inn{F-\E F}{T-\E T}_\omega
   =\E\inn{F-\E F}{T_o-\E T_o}_\omega.
\]
The two risks in \eqref{eq:records}, before multiplying by \(C\),
are \(D+v/k_\omega\) and \(D+v+t-2c\).
For \(d=1-1/(Ck_\omega)>0\), Cauchy--Schwarz yields
\(2c\le d v+t_o/d\).
If \(d=0\), condition \eqref{eq:test} forces the selected
coefficients to have zero seminorm.  Thus \(c=t_o=0\), and we set
\(t_o/d=0\).
In both cases
\[
 C(D+v+t-2c)\ \ge\ CD+v/k_\omega+C(t-t_o/d).
\]
The last difference can be negative in one draw.  On averaging it
becomes
\[
 \E_\omega(t-t_o/d)
   =\sum_{j:w_j>0} \Var(Y_j)\, w_j
          \bigl(a_{j0}-H_{a^{(j)}}(C)\bigr)\ \ge\ 0 .
\]
This proves \eqref{eq:records}.
When every reading lies in \([-1,1]\), \(Y\) is a random population
in the cube independent of the design, so the expected exact loss is
bounded by the worst exact loss.  A uniform bound on the exact
risk controls each draw's loss separately because the draw has positive
probability.  The argument therefore applies in the seminorm even
when components in its nullspace are unbounded.
\end{proof}

For equal \(k\), the key step can also be seen in the inequality
\[
 \E_\omega c\ \le\
 \sqrt{(\E_\omega v)(\E_\omega t_o)}
 \ \le\ \sqrt{\rho(\E_\omega v)(\E_\omega t)}.
\]
Consequently \(\E_\omega(v+t-2c)\ge(1-\rho)\E_\omega v\).
The observations contribute only \(\E_\omega v/k\) to the error of
the average.  This explains the threshold in Corollary~\ref{cor:common}.

\section{Different counts at different sites}
\label{sec:upper}

The construction below uses only the sign values of an exact rule.
It works even if one site has a single reading and another has a
hundred.  It also avoids applying a rule designed for the cube
directly to unbounded data.

\paragraph{Interpolation.}
For \(z\in\R^{A_\omega}\) define
\begin{equation}\label{eq:interpolate}
 f_\omega(z)=\sum_{\varepsilon\in\sgnset^{A_\omega}}
      Q_\omega(\varepsilon)
      \prod_{j\in A_\omega}\frac{1+\varepsilon_j z_j}{2}.
\end{equation}
This polynomial is affine in each coordinate separately and equals
\(Q_\omega\) on the vertices.  On the cube it averages the rule over
independent signs of means \(z_j\).
This endpoint construction appears in
\cite[Corollary~1]{schlag2007},
\cite[proof of Theorem~1]{hull2026} and
\cite[proof of Theorem~2.3]{sudijono2026}.
Outside the cube some weights can be negative.  Only the polynomial
identity will be used there.

Let \(Z\) be a full population of independent signs with means \(x_j\).
The expected estimate at the selected signs is \(f_\omega(x_{A_\omega})\)
and the expected target is \(T_\omega(x)\).
By Jensen's inequality and independence of the design,
\begin{equation}\label{eq:vertex}
 \E_\omega\norm{f_\omega(x_{A_\omega})-T_\omega(x)}_\omega^2
 \le \E_{\omega,Z}\norm{Q_\omega(Z_{A_\omega})-T_\omega(Z)}_\omega^2
 \le r
\end{equation}
whenever \(Q\) has risk at most \(r\) on sign populations.

For the left inequality in \eqref{eq:ratio}, fix any rule on readings
with worst risk at most \(r\).  The same bound holds for this rule on
every deterministic sign population, since each such law belongs to
the class in Section~\ref{sec:model}.  At each selected site, repeat
its exact sign as many times as the draw specifies and apply the rule.
This gives a single vertex rule \(Q\) with the same guarantee.
Equation~\eqref{eq:vertex} extends the guarantee to the entire cube.
Both steps preserve linearity.  Taking infima gives the inequality
even if the class consists of just the \(2^N\) deterministic sign
populations.

\paragraph{The rule on readings.}
Write \(\bar Y_j\) for the average at selected site \(j\) in the
current draw.  Use
\begin{equation}\label{eq:rule}
 \widehat T_\omega=f_\omega\big((\bar Y_j)_{j\in A_\omega}\big).
\end{equation}
For sign observations, this is the average of \(Q_\omega\) over all
ways of choosing one reading per site.  Separate affinity gives the
same interpretation for general readings with \(f_\omega\) in place
of \(Q_\omega\).
This is a product-form estimator in the sense of
Kuntz, Crucinio and Johansen \cite[Theorem~1 and \S4]{kuntz2022}.
Their unequal-sample variance identity is the reason the following
calculation has a product of reciprocal counts for each interaction.

\begin{lemma}[Conditional loss]\label{lem:expansion}
Fix \(x,\omega\) and abbreviate \(A=A_\omega\).
There are coefficients \(u_S\), depending on \(x,\omega\), such that
\begin{equation}\label{eq:center}
 f_\omega(z)=f_\omega(x_A)+
  \sum_{\varnothing\ne S\subseteq A} u_S\prod_{j\in S}(z_j-x_j).
\end{equation}
Write \(u_j=u_{\{j\}}\) on \(A\) and \(u_j=0\) off \(A\).
Put \(v_j=1-x_j^2\) and
\(D_\omega=\norm{f_\omega(x_A)-T_\omega(x)}_\omega^2\).
Suppressing the subscript on the norm and on the coefficients \(b_j\),
the conditional exact loss averaged over \(Z\) is
\begin{equation}\label{eq:exact-exp}
 L_\omega=D_\omega+\sum_j\norm{u_j-b_j}^2v_j+
 \sum_{\substack{S\subseteq A\\ |S|\ge2}}\norm{u_S}^2
                   \prod_{j\in S}v_j .
\end{equation}
The conditional risk of \eqref{eq:rule} is at most
\begin{equation}\label{eq:rep-exp}
 L'_\omega=D_\omega+\sum_{j\in A}\norm{u_j}^2\frac{v_j}{n_{\omega j}}+
 \sum_{\substack{S\subseteq A\\ |S|\ge2}}\norm{u_S}^2
                   \prod_{j\in S}\frac{v_j}{n_{\omega j}} .
\end{equation}
Equality holds in \eqref{eq:rep-exp} for sign laws.
\end{lemma}

\begin{proof}
Expand the polynomial around \(x_A\) to obtain \eqref{eq:center}.
When the inputs are independent and have means \(x_j\), distinct
products of centered inputs are orthogonal.  A coordinate in their
symmetric difference occurs just once and has mean zero.
Each product has second moment equal to the product of the variances.
This calculation also gives square integrability and uses no higher
moments.  It remains valid when some variances vanish.

For \(Z\), the variances are \(v_j\) and the random target has
first-order coefficients \(b_j\) on all sites.  For \(\bar Y\),
the variances are at most \(v_j/n_{\omega j}\), with equality for
sign observations, and the target is fixed at \(T_\omega(x)\).
Subtracting the relevant target gives the two expressions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:transfer}]
The reverse comparison was proved in \eqref{eq:vertex}.
In \(C L_\omega-L'_\omega\) all terms of order at least two
are nonnegative, as each count in their denominators is at least one.
For a selected site with \(k=n_{\omega j}\) and \(Ck>1\), complete
the square in its first-order coefficient to obtain
\begin{align}
 C\norm{u_j-b_j}^2-\frac{\norm{u_j}^2}{k}
 &=\left(C-\frac1k\right)
   \norm{u_j-\frac{C}{C-1/k}b_j}^2
       -\frac{C\norm{b_j}^2}{Ck-1} .\label{eq:square}
\end{align}
When \(Ck=1\), the condition implies \(\norm{b_j}=0\)
and the left side is zero.
An omitted site contributes \(C\norm{b_j}^2\) before multiplication
by \(v_j\).  Thus in expectation the first-order terms contribute
at least
\[
 C\sum_{j:w_j>0}v_j w_j\bigl(a_{j0}-H_{a^{(j)}}(C)\bigr)\ \ge\ 0.
\]
Keeping the constant terms and using \eqref{eq:vertex} gives
\begin{equation}\label{eq:slack}
 \E\norm{\widehat T_\omega-T_\omega(x)}_\omega^2
 \le C\E_\omega L_\omega-(C-1)\E_\omega D_\omega
 \le Cr-(C-1)\E_\omega D_\omega.
\end{equation}
The rule \eqref{eq:rule} is polynomial, hence continuous.  For
a linear \(Q\) it simply applies \(Q\) to the site averages.
Taking infima proves the risk bound in either class.  At \(C=1\)
the two constructions transfer any attainable guarantee in both
directions, whether or not an optimal rule has been chosen.
\end{proof}

\section{Strict improvement at fixed population size}
\label{sec:strict}

The first-order calculation can be sharp for the transferred rule.
There is still room to improve the rule itself.  Its squared bias
was multiplied by one in the repeated experiment and by \(C\)
in the comparison.  When \(C>1\), that difference allows a little
shrinkage toward zero.

\begin{corollary}[Finite designs]\label{cor:strict}
Suppose \(1<C<\infty\) satisfies the conditions of
Theorem~\ref{thm:transfer}.  Let \(M>0\) be any upper bound on
\(\E_\omega\norm{T_\omega(x)}_\omega^2\) over the cube.  Then
\begin{equation}\label{eq:strict}
 R_{\rep}\le\frac{C R_{\ex}}{1+(C-1)R_{\ex}/M}.
\end{equation}
Suppose at least one site is relevant and put
\[
 W=\sum_j w_j,\qquad
 \alpha=\frac{\sum_{j:w_j>0} w_j a_{j0}}{W}.
\]
Then \(\alpha>0\) and
\begin{equation}\label{eq:strictN}
 \frac{R_{\rep}}{R_{\ex}}\le
 \frac{C}{1+(C-1)\alpha/N}<C .
\end{equation}
In particular, \(\alpha=a_0\) for a common profile \(a\).
Both statements apply separately to linear and unrestricted risks.
\end{corollary}

\begin{proof}
Start with an exact guarantee \(r\) and the transferred rule
\(\widehat T\).  Its conditional bias is
\(d_\omega=f_\omega(x_{A_\omega})-T_\omega(x)\).
For \(0\le s\le1\) write \(T=T_\omega(x)\) and expand
\[
 \E\norm{s\widehat T-T}_\omega^2
 =s^2\E\norm{\widehat T-T}_\omega^2
   -2s(1-s)\E_\omega\inn{d_\omega}{T}_\omega
   +(1-s)^2\E_\omega\norm{T}_\omega^2 .
\]
Use \eqref{eq:slack} and complete the square in \(d_\omega\).
The result is at most
\(s^2Cr+C(1-s)^2M/(C-1)\).
Taking \(s=M/(M+(C-1)r)\) gives \eqref{eq:strict} with \(r\)
in place of \(R_{\ex}\).  Let \(r\) decrease to \(R_{\ex}\).

Every relevant site has \(a_{j0}>0\) by \eqref{eq:test}, so
\(\alpha>0\).  Independent fair signs on the coordinates give
Bayes risk \(\alpha W\) in the exact experiment.  Indeed, the
unobserved signs remain independent and have conditional variance
one.  The conditional mean of the target is the sum of its observed
terms.  Thus \(R_{\ex}\ge \alpha W>0\).
Cauchy--Schwarz permits \(M=NW\), proving \eqref{eq:strictN}.
One can use the same scale for every sign guarantee \(r\).
In the bound before optimization use \(M=Nr/\alpha\), which is
valid since \(r\ge\alpha W\).  The scale then reduces to
\(s=1/(1+(C-1)\alpha/N)\).
\end{proof}

For a fixed scalar target \(T(x)=\sum_j b_jx_j\) and ordinary
squared loss, the exact-data bound in this proof reads
\(R_{\ex}\ge\alpha W=\sum_j b_j^2(1-\pi_j)\), where \(\pi_j\)
is the inclusion probability of site \(j\).  Karwa and Airoldi
\cite[Corollary~4.1.3, (16)]{karwa2026} give this bound for all
estimators under the sampling designs induced by treatment assignment.

For any fixed common profile \(a\) with \(1<C(a)<\infty\), such as
the second row of Table~\ref{tab:counts}, \eqref{eq:strictN} gives a
uniform gap below \(C(a)\) for bounded \(N\), since \(a_0>0\).

Fixing only the value \(C>1\) of the sharp factor allows a different
limit.  Take one site and let \(k\) grow, with
\(a_0=1/(Ck)\) and \(a_k=1-a_0\).  Corollary~\ref{cor:common}
gives \(C(a)=C\) for every \(k\).  Here \(R_{\ex}=a_0\) by the
fair-sign lower bound and the rule reporting zero when omitted and
the exact value otherwise.  Conditional on selection, every repeated
rule has risk at least \(1/(1+\sqrt{k})^2\) at some sign mean by
Lemma~\ref{lem:signs} below with \(s=\sqrt{k}\).  Keeping just the
selected contribution at that mean gives, in either class,
\[
 \frac{Ck-1}{(1+\sqrt{k})^2}
 \le \frac{R_{\rep}}{R_{\ex}}\le C .
\]
The lower bound tends to \(C\) even though \(N=1\).

\section{Why every smaller factor fails}
\label{sec:sharp}

The proof will randomize the number of sites sampled and the number
of readings per selected site.  For exact observations an ordinary
sample mean suffices for an upper bound.  For the opposite direction
one could try to make all response laws identical and invoke the
minimax risk for a binomial experiment of each realized size.
That would allow a different hard mean in every draw.
The next lemma gives a single mean for the mixture.

\subsection{A common mean across the draws}

\begin{lemma}[Random numbers of signs]\label{lem:signs}
An observed finite draw \(\omega\), independent of the parameter,
specifies \(l_\omega\ge0\) independent signs of common mean
\(t\in[-1,1]\).  For every \(s>0\) and every estimator \(Q\),
there exists a single \(t\) such that
\begin{equation}\label{eq:signfloor}
 \E_t(Q-t)^2\ \ge\
 \E_\omega\frac{s}{(1+s)(l_\omega+s)} .
\end{equation}
\end{lemma}

Tao \cite[\S4, (6), (8)--(9)]{tao2026} gives this bound on the
probability scale for random response counts.  Taking the beta
parameter \(\alpha=s/2\) and multiplying squared error by four
gives \eqref{eq:signfloor} on the sign scale.  The two-budget
design problem in \cite{sakladweights} uses the same bound.
It is the Bayes lower bound for the prior that makes \((1+t)/2\)
a symmetric beta variable of parameters \(s/2,s/2\).
Indeed, at a fixed \(l\), the posterior mean of \(t\) is the signed
sum divided by \(l+s\).  Its integrated risk is
\(s/[(1+s)(l+s)]\) since the prior has second moment \(1/(1+s)\)
for \(t\).
At a fixed number \(l>0\), taking \(s=\sqrt l\) gives
the classical binomial risk \(1/(1+\sqrt l)^2\) on the sign scale
\cite{wald1950,hodges1950}.  We include a direct proof by
differentiation, following the approach of Hodges and Lehmann
\cite[\S2, Problem~5]{hodges1951}.

\begin{proof}
Condition on a draw and write \(l=l_\omega\), with \(S\) the
sum of its signs.  For any fixed function \(h\) of this record,
\begin{equation}\label{eq:score}
 (1-t^2)\frac{d}{dt}\E_t h
   =\E_t[(S-lt)h].
\end{equation}
Indeed the sign probabilities are \((1\pm t)/2\).
Differentiating the product on the open interval gives the identity,
and both sides are polynomials.

Use \(S/(l+s)\) as a reference estimator.
Its risk is \([l(1-t^2)+s^2t^2]/(l+s)^2\).
Put \(h=Q_\omega-S/(l+s)\) and \(g_\omega(t)=\E_t h\).
Expand the square around the reference and drop \(\E_t h^2\).
Equation~\eqref{eq:score} gives the lower bound
\[
 \frac{l(1-t^2)+s^2t^2}{(l+s)^2}
 +\frac{2}{l+s}\big[(1-t^2)g'_\omega(t)-stg_\omega(t)\big].
\]
Let \(D_s g=(1-t^2)g'-stg\).  As \(D_s(t)=1-(1+s)t^2\),
the last display is
\[
 \frac{s}{(1+s)(l+s)}
 +D_s\left(\frac{2g_\omega(t)}{l+s}
            +\frac{(l-s^2)t}{(1+s)(l+s)^2}\right).
\]
Average over the draw and call the averaged polynomial in parentheses
\(G\).  At some point of \([-1,1]\), \(D_sG\ge0\).
Indeed, either \(G(-1)\ge0\), or \(G(1)\le0\), or \(G\)
crosses from a negative value to a positive value.
In the first two cases the corresponding endpoint works.
In the third, the first zero has nonnegative derivative from the left.
This proves \eqref{eq:signfloor} for one common \(t\).
\end{proof}

The fixed-size equalizer and its beta-prior interpretation also
explain the role of \(s\).  We may tune \(s\) to the whole design
before it is drawn.  Choosing \(s\) separately after learning the
sample size would not justify \eqref{eq:signfloor}.

\subsection{Choosing the sampling fractions}

Let \(a_0,a_1,\ldots\) be a probability vector of finite support.
The following argument works unchanged if labels with equal positive
counts are kept separate.

\begin{lemma}[Allocating the omitted mass]\label{lem:allocation}
Suppose \(1\le C<\infty\) and \(H_a(C)>a_0\).
On the finite set \(K=\{k\ge1:a_k>0\}\) there are probabilities
\(d_k>0\) and sampling fractions \(0<q_k\le1\) with
\begin{equation}\label{eq:allocate}
 \sum_{k\in K}d_k=1,\qquad d_k q_k=a_k,\qquad
 Ck(1-q_k)<1\quad(k\in K).
\end{equation}
\end{lemma}

\begin{proof}
Let \(e_k\) be the share of omitted mass assigned to draw type \(k\).
We want \(d_k=a_k+e_k\) and \(q_k=a_k/d_k\).
The last inequality in \eqref{eq:allocate} then amounts to
\((Ck-1)e_k<a_k\).
If \(Ck=1\) for some \(k\in K\), give that type the whole mass
\(a_0\) and all others zero.  Otherwise take
\[
 e_k=\frac{a_0}{H_a(C)}\frac{a_k}{Ck-1}.
\]
These quantities sum to \(a_0\) and meet the strict inequalities
because \(a_0/H_a(C)<1\).
\end{proof}

\subsection{A common finite population size}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
First let \(0\le C<1\).  One site suffices.
Draw its count \(k\) with probabilities \(a_k\).
The exact rule reporting the value when selected and zero otherwise
has worst error \(a_0\).  If \(a_0>0\), put equal prior mass on the two deterministic
site values \(1,-1\).  When the site is missed the conditional
variance is one, so every repeated rule has worst risk at least
\(a_0\).
If \(a_0=0\), Lemma~\ref{lem:signs} gives a strictly positive lower
bound, while the exact error is zero.

Now let \(1\le C<C(a)\).
Use Lemma~\ref{lem:allocation} to choose \(d_k,q_k\).
Select a single \(s>0\) so large that for every \(k\in K\)
\[
 \Delta_k=s-Ck(1-q_k)(1+s)>0.
\]
This is possible by \eqref{eq:allocate}.  Define
\(B_k=s+C(1+s)(k+s)\).
Take any integer \(N>1\) large enough that
\begin{equation}\label{eq:size}
 N>\max_{k\in K}\frac{1+B_k/\Delta_k}{q_k}.
\end{equation}

Draw a type \(k\) with probability \(d_k\).
Round \(Nq_k\) to an integer \(m\) by randomizing between its floor
and ceiling with mean \(Nq_k\).  For an integer use that integer.
Select \(m\) of the \(N\) sites uniformly without replacement, and take
\(k\) readings at each selected site.  Reveal the entire draw.
The inequalities
\[
  1\le m\le N,\qquad m>Nq_k-1>B_k/\Delta_k
\]
hold for each realized \(m\).  Each site is selected in type \(k\)
with unconditional probability \(d_k\E[m\mid k]/N=d_k q_k=a_k\).
In particular this is a finite design with the prescribed profile.

For exact data estimate the population mean \(\bar x\) by the sample
mean.  Given \(k,m\), its mean squared error is
\begin{equation}\label{eq:srs}
 \frac{N-m}{m(N-1)}
 \left(\frac1N\sum_{j=1}^N x_j^2-\bar x^2\right)
 \ \le\ \frac{N-m}{m(N-1)}.
\end{equation}
This is the usual finite-population correction
\cite[Chapter~2]{cochran1977}.
Indeed, expand the square of the sampled sum of \(x_j-\bar x\)
and use inclusion probabilities \(m/N\) and
\(m(m-1)/(N(N-1))\) for a single index and a pair of distinct
indices.  The ordered cross-products of the centered numbers sum
to the negative of their sum of squares.

For readings use the subfamily in which every answer is an independent
sign of a common mean \(t\).  The target is then \(t\) and the number
of signs is \(mk\).
We claim that at every possible pair \(k,m\),
\begin{equation}\label{eq:finite-gap}
  C\frac{N-m}{m(N-1)}
  < \frac{s}{(1+s)(mk+s)}.
\end{equation}
After multiplying by the positive denominators and dividing by
\(mN\), the gap to check is
\begin{align*}
 &s(1-1/N)-C(1+s)(k+s/m)(1-m/N)\\
 &\qquad\ge \Delta_k-\frac{s}{N}
               -C(1+s)\left(\frac{k}{N}+\frac{s}{m}\right)
 \ \ge\ \Delta_k-\frac{B_k}{m}>0 .
\end{align*}
Here we used \(1-m/N\le1-q_k+1/N\) on the part multiplied
by \(k\) and \(1-m/N\le1\) on the other part.

Finally take \(E=\E[(N-m)/(m(N-1))]\).
Equation~\eqref{eq:srs} bounds the exact rule's risk by \(E\).
The expectation of the right side of \eqref{eq:finite-gap}
exceeds \(CE\) and, by Lemma~\ref{lem:signs}, is a lower bound for
the repeated minimax risk.  This bound holds uniformly over rules.
If \(a_0=0\), the construction selects every site in every draw,
so no finite comparison is possible.
\end{proof}

The construction explains why the comparison condition adds fractions
over the possible counts.  To defeat the factor \(C\), type \(k\)
can be assigned an omitted mass strictly below \(a_k/(Ck-1)\).
A distribution of the whole omitted mass among these types is
possible precisely when their combined allowance exceeds \(a_0\).

\input{correlated}
\input{matrices}
\input{related}

\section{Scope and verification}
\label{sec:formal}

The transfers and separation examples use a sampling law chosen
independently of the population and the responses.  Stopping after a
favorable answer can change the conditional law of the observed
responses.  Independence across sites is also consequential.
The centered products in Lemma~\ref{lem:expansion} need not be
orthogonal if several sites share a random input.

\input{formal-scope}

\paragraph{Research assistance.}
Claude Opus 5.6, GPT 6.3 Astra, and Gemini 4 Neon assisted substantially with
mathematical development, literature searches, drafting, and Lean
formalization under the author's direction.

\end{document}

%% file: correlated.tex
\section{What if repeated readings are correlated?}
\label{sec:correlated}

Positive correlation reduces the precision of an average.  We now let
each site supply a sequence fixed in law before the design is drawn.
Its length need only equal the largest count used by the design.
A draw with count \(k\) at the site reveals its first \(k\) readings.
The sequences at different sites remain independent of one another
and jointly independent of the design.  At site \(j\) each reading
has mean \(x_j\) and second moment at most one.  For a given
\(0\le\lambda\le1\) suppose
\begin{equation}\label{eq:covcap}
 \operatorname{Cov}(Y_{jr},Y_{js})\le\lambda(1-x_j^2)
    \qquad(r\ne s).
\end{equation}
For signs of nondegenerate mean, equality specifies the usual
intraclass correlation.  Equation~\eqref{eq:covcap} also makes sense
for deterministic signs and general real readings.

Write
\begin{equation}\label{eq:effective}
 \nu_k=\frac{k}{1+(k-1)\lambda},\qquad
 H_a^\lambda(C)=\sum_{\substack{k\ge1\\a_k>0}}\frac{a_k}{C\nu_k-1}.
\end{equation}
The effective count \(\nu_k\) is classical in survey sampling,
cluster trials and repeated measurements
\cite{kish1965,donner1981,rao1992,rutterford2015,faes2009}.
Park and Lee \cite[\S2]{park2002} explain why substituting an
average cluster size in a design effect requires care.
Here we apply the variance calculation within each realized count.
Ahn, Hu and Lee \cite[\S2]{ahn2012} compare weighting schemes
for binary observations with unequal cluster sizes.
Bay and Yearick \cite[Proposition~1]{bay2026} use the same quantity
for exchangeable model responses.
What requires proof here is that even a procedure using the full
sequence cannot improve the resulting universal comparison.

\begin{theorem}[Fixed within-site correlation]\label{thm:correlated}
For the repeated experiment under \eqref{eq:covcap},
the transfer and shrinkage conclusions of Theorem~\ref{thm:transfer}
and Corollary~\ref{cor:strict} hold with \(H^\lambda\) in place
of \(H\) in \eqref{eq:test}.

For a common profile \(a\), every nonnegative factor smaller than
the least \(C\ge1\) satisfying \(H_a^\lambda(C)\le a_0\) admits
a finite separating design for the population mean, with the
convention that the least factor is infinite when the test never
holds.  As in Theorem~\ref{thm:sharp}, the comparison fails between
a linear exact rule and arbitrary repeated rules.  Here the
separation uses only exchangeable sign sequences with equality
in \eqref{eq:covcap}, independent across sites.
\end{theorem}

For the mean with common inclusion probability \(0<p<1\) and a fixed count \(k\)
when included, all such designs have equal minimax risks precisely when
\[
  k(1-p-\lambda)\ \ge\ 1-\lambda.
\]
Indeed the criterion is \(\nu_k(1-p)\ge1\).
At half coverage, correlation \(1/4\) increases the threshold from
two readings to three.  Correlation \(1/2\) precludes a finite
threshold.

\begin{proof}
By expanding the variance of a sum, \eqref{eq:covcap} gives
\(\Var(\bar Y_j)\le (1-x_j^2)/\nu_k\) for \(k\) readings.
The site averages are independent in each draw and \(\nu_k\ge1\).
Thus \eqref{eq:rep-exp} through \eqref{eq:slack} and the shrinkage
proof hold with these effective counts.  Deterministically repeated
signs still give the reverse inequality via \eqref{eq:vertex}.

\paragraph{A family with the required information.}
We construct exchangeable signs of mean \(t\), for \(t\) in a
neighborhood of zero, attaining equality in \eqref{eq:covcap}.
The aim is Fisher information exactly \(\nu_k\) at zero for
\emph{every} prefix length \(k\) under the same family.

Choose \(L\ge2\) at least the largest count and write
\(c_k=1+(k-1)\lambda\), \(S_k=\sum_{i=1}^kY_i\).
Begin with a fair sign and use the transition rule
\[
 \Pr_0(Y_{k+1}=1\mid Y_{1:k})=\frac12
            \left(1+\frac{\lambda S_k}{c_k}\right),
        \qquad 1\le k<L.
\]
For \(0<\lambda<1\) this is the two-color P\'olya urn
\cite{eggenberger1923,blackwell1973}.  With \(h=1/\lambda-1\),
a string of \(b\) plus signs and \(d\) minus signs has probability
\((h/2)_b(h/2)_d/(h)_{b+d}\), where
\((z)_b=\prod_{i=0}^{b-1}(z+i)\), by multiplying the transitions.
This is the usual beta-binomial mixture on strings
\cite{skellam1948}.  At the endpoints the law gives independent
fair signs or repeats one fair sign.  In all cases the signs are
exchangeable and \(\E_0 Y_1Y_2=\lambda\).
An independent Lean formalization of P\'olya urn probabilities
and permutation invariance appears in Linglib \cite{linglib2026}.

For each \(1\le k\le L\) multiply the base probability of a prefix by
\begin{equation}\label{eq:tilt}
 M_k(t)=1+\frac{tS_k}{c_k}
   +\frac{t^2(1+2\lambda)(S_k^2-kc_k)}{2c_kc_{k+1}} .
\end{equation}
The linear and centered quadratic terms, when nonzero, are the
low-degree cases of the beta-binomial orthogonal polynomials for
\(0<\lambda<1\) \cite[Proposition~5.1]{griffiths2011}.
We check the required identities directly, including the endpoints.

These factors are positive for sufficiently small \(|t|\), since
there are only finitely many prefixes.  They have mean one and are
consistent under truncation.  Indeed, if \(\E_k\) conditions on
the first \(k\) signs under the base law, the transition gives
\begin{align*}
 \E_k S_{k+1}&=\frac{c_{k+1}}{c_k}S_k,\\
 \E_k\big[S_{k+1}^2-(k+1)c_{k+1}\big]
    &=\frac{c_{k+2}}{c_k}(S_k^2-kc_k).
\end{align*}
Thus \(\E_k M_{k+1}(t)=M_k(t)\) and \(M_1(t)=1+tY_1\).
Tilting the length-\(L\) law once gives all the stated prefix laws
and preserves exchangeability.  The first two prefixes yield
\[
 \E_t Y_1=t,\qquad
 \E_t Y_1Y_2=\lambda+(1-\lambda)t^2,
\]
since the second-order part of \(M_2(t)\) is
\(t^2(Y_1Y_2-\lambda)/(1+\lambda)\).
It is this correction that maintains the specified correlation
without changing the score at zero.

For the mass \(p_{k,t}\) on a prefix of length \(k\), the score
on its support satisfies
\[
 \left.\partial_t\log p_{k,t}(Y_{1:k})\right|_{t=0}=\frac{S_k}{c_k}.
\]
Since \(\E_0 S_k^2=k[1+(k-1)\lambda]\), the Fisher information
satisfies
\begin{equation}\label{eq:information}
 I_k(t)=\E_t\big[(\partial_t\log p_{k,t}(Y_{1:k}))^2\big],
 \qquad I_k(0)=\nu_k .
\end{equation}
It is continuous near zero since the support is finite and locally
constant and the positive probabilities are smooth there.

\paragraph{One parameter for all draws.}
Suppose \(C\ge1\) fails the modified test.  Apply the proof of
Lemma~\ref{lem:allocation} with \(\nu_k\) in place of the numerical
value of \(k\), retaining \(k\) as the physical count.  Obtain
\(d_k q_k=a_k\) and choose
\[
  \max_{k\in K}C\nu_k(1-q_k)<\eta'<\eta<1.
\]
Take \(0<\epsilon<1\) so small that the laws are defined
and \(I_k(t)\le\nu_k/\eta\) for every active count throughout
\([-\epsilon,\epsilon]\).  This uses the finiteness of \(K\).
Round \(Nq_k\) to \(m\) and select \(m\) sites as in the proof of
Theorem~\ref{thm:sharp}.  We will take \(N\) large enough that
\(m\ge1\).  At every site take an independent copy of the above
sequence with the same parameter \(t\).  The population mean is \(t\).

Conditional on a complete draw \(\omega\) of type \(k\) and size \(m\),
the data have product mass \(P_{\omega,t}\) with \(m\) factors
\(p_{k,t}\).  Write \(s_\omega=\partial_t\log P_{\omega,t}\).
Given \(\omega\), the score is a sum of independent centered
scores.  Hence its second moment is \(mI_k(t)\le 1/D_\omega\), where
\[
 D_\omega=\frac{\eta}{m\nu_k},\qquad
 A=\E_\omega D_\omega,\qquad D_*=\max_\omega D_\omega .
\]

Use the differential approach of Hodges and Lehmann
\cite[\S2]{hodges1951}.  For a rule \(Q\), write
\[
 R(t)=\E_t(Q-t)^2,\qquad G(t)=\E_t[D_\omega(Q-t)],
\]
both averaged also over the design.  Differentiating the finite sum
gives \(G'(t)=\E_t[D_\omega(Q-t)s_\omega]-A\).
Expanding the square of \(Q-t-D_\omega s_\omega\) and using
\(\E_t[D_\omega^2s_\omega^2]\le A\) yields
\[
 R(t)\ge A+2G'(t).
\]
If \(R(t)\le A\) throughout the interval, Cauchy--Schwarz gives
\(|G(t)|\le\sqrt{\E_\omega[D_\omega^2]A}\le A\sqrt{D_*}\).
Apply the mean value theorem between the endpoints to obtain some
\(t\) with \(G'(t)\ge -A\sqrt{D_*}/\epsilon\).
In either case
\begin{equation}\label{eq:mvt}
 \sup_{|t|\le\epsilon}R(t)
   \ge A\left(1-\frac{2\sqrt{D_*}}{\epsilon}\right).
\end{equation}

As \(N\) increases, the smallest \(m\) grows without bound and
\(D_*\) tends to zero.  Choose a finite \(N>1\) large enough that
\[
  \eta\left(1-\frac{2\sqrt{D_*}}{\epsilon}\right)>\eta',
  \qquad C\nu_k\frac{N-m}{N-1}<\eta'
\]
for all active \(k\) and both roundings of \(m\).  The second
condition is possible since
\((N-m)/(N-1)\to1-q_k\).

The right side of \eqref{eq:mvt} now exceeds
\(\E_\omega[\eta'/(m\nu_k)]\), which in turn exceeds
\(C\E_\omega[(N-m)/(m(N-1))]\).  By \eqref{eq:srs}, this is the
required strict comparison with the exact sample mean.
For \(0\le C<1\) and \(a_0>0\), use the one-site argument with
deterministic signs.  If \(a_0=0\), the separation at \(C=1\)
applies to every smaller \(C\).
\end{proof}

%% file: matrices.tex
\subsection{Ordered readings with a given correlation matrix}
\label{sec:matrix}

An exchangeable model can be too restrictive for readings taken
in time order.  For example, a system may reuse the previous
response with some probability and otherwise start fresh.
At a constant copying probability this is the first-order discrete
autoregressive model \cite{jacobs1978,jacobs1983}, reviewed in
\cite[Definition~2.1]{nalpantidi2025}.  Its correlations decay
with the number of steps separating the observations.

Fix a positive definite \(L\times L\) correlation matrix \(R\).
The design uses counts at most \(L\).
Replace \eqref{eq:covcap} at site \(j\) by a bound in the
positive semidefinite order,
\begin{equation}\label{eq:matrix-cap}
 \operatorname{Cov}(Y_{j,1:L})\preceq (1-x_j^2)R .
\end{equation}
Write \(R_k\) for the leading \(k\times k\) submatrix and
\(\mathbf1\) for a vector of ones of the requisite length.
The generalized least-squares weights
\cite{aitken1936} are proportional to \(u_k=R_k^{-1}\mathbf1\).

\begin{proposition}[Ordered readings]\label{prop:matrix}
For real readings under \eqref{eq:matrix-cap}, replace
\(k\) in the denominators of \eqref{eq:test} by
\[
 \nu_k=\mathbf1^\top R_k^{-1}\mathbf1 .
\]
Then the transfer and shrinkage bounds hold under the new test.
For a common profile, let \(C_*\) be the least factor at least
one passing the new test, or infinity if none passes.  For each
\(0\le C<C_*\), a finite design for the population mean admits
a linear exact guarantee \(E\) with \(R_{\rep}>CE\).  This holds
even for unrestricted repeated rules tested just on real readings
attaining the covariance bound with equality.

If \(u_k\ge0\) for every \(k\), the same conclusions hold when
the inequality in \eqref{eq:matrix-cap} is imposed entrywise.
In either case the separating examples can use signs alone if
\begin{equation}\label{eq:matrix-hyp}
 \gamma_k=R_k^{-1}R_{1:k,k+1},\qquad
               \lVert \gamma_k\rVert_1<1\quad(1\le k<L).
\end{equation}
\end{proposition}

\begin{proof}
The effective count is classical for a common mean with known
correlations \cite{faes2009}.  The inverse covariance weighting
also appears in the estimating equations of Liang and Zeger
\cite[\S3, (6)]{liang1986}.  For \(k\) readings use the weighted
average \(u_k^\top Y_{1:k}/\nu_k\) at each site, suppressing its
index and writing \(x\) for its mean.  Its variance is at most
\((1-x^2)u_k^\top R_ku_k/\nu_k^2=(1-x^2)/\nu_k\).
This follows by testing \eqref{eq:matrix-cap} on the weights.
For an entrywise bound use their assumed nonnegativity.
Also \(1/\nu_k\) is the minimum of \(v^\top R_kv\) subject to
\(v^\top\mathbf1=1\), by Cauchy--Schwarz in the \(R_k\) inner
product.  Choosing just one reading shows \(\nu_k\ge1\).
The proof by interpolation and the shrinkage step therefore apply.

\paragraph{Two base laws.}
The converse requires one experiment that is difficult at every
prefix.  We first build its law \(P_0\) at mean zero, using a
finite alphabet.  In both constructions \(P_0\) is strictly
positive on all words of that alphabet. For real readings these
are words of innovations, with reading vectors restricted to their
images under the triangular map. For sign readings they are the sign
words themselves.  The reading vector
\(Y\) has a symmetric law under simultaneous sign reversal,
covariance \(R\), and a linear conditional mean at every step.

For real readings write \(R=BB^\top\) with \(B\) lower
triangular and invertible.  Let \(X_i\) be independent, with
probability \(1/8\) at each of \(\pm2\) and \(3/4\) at zero.
Set \(Y=BX\).  The \(X_i\) have mean zero and variance one.
A prefix of the readings determines, and is determined by,
the corresponding prefix of innovations.  In particular the
conditional mean of \(Y_{k+1}\) is a linear function of the
first \(k\) readings.

For sign readings under \eqref{eq:matrix-hyp}, start with the
conditional linear family of Qaqish \cite{qaqish2003}.
Draw \(Y_1\) as a fair sign and set
\(\E_0[Y_{k+1}\mid Y_{1:k}]=\gamma_k^\top Y_{1:k}\).
The strict bound makes both conditional probabilities positive.
Reversing all signs preserves the law.  Given covariance \(R_k\)
on the first \(k\) signs, their covariances with the next sign
equal \(R_k\gamma_k=R_{1:k,k+1}\), proving the required
covariance by induction.

\paragraph{A common score.}
Put \(Z_k=u_k^\top Y_{1:k}\).
By iterated linear prediction,
\(\E_0[Z_L\mid Y_{1:k}]\) is linear in \(Y_{1:k}\).
Its covariances with these readings are all one since
\(Ru_L=\mathbf1\).  Invertibility of \(R_k\) therefore gives
\[
 \E_0[Z_L\mid Y_{1:k}]=Z_k,\qquad
 \E_0 Z_k^2=u_k^\top R_k u_k=\nu_k .
\]

We also need weights \(Q\) on the same words with mass one,
first moments zero and second moments \(\sum QY_iY_j=1\) for
all \(i,j\).  For signs take equal mass on the two constant
words.  For real readings the constant vectors can lie outside
the support, but signed weights suffice.  At the nodes
\(0,2,-2\), the Lagrange weights for evaluation at \(a\)
are \cite[eq.~(3.3.1)]{temme}
\begin{equation}\label{eq:innovations}
  1-a^2/4,\qquad a^2/8+a/4,\qquad a^2/8-a/4.
\end{equation}
Their first two raw moments are \(a,a^2\).
Take their coordinatewise product at \(h=B^{-1}\mathbf1\)
and average it with the product at \(-h\).  This integrates
quadratics in \(Y=BX\) just as equal masses at
\(\pm\mathbf1\) would.

For small \(|t|\) define
\begin{equation}\label{eq:matrix-tilt}
 P_t=(1-t^2+tZ_L)P_0+t^2Q .
\end{equation}
The total mass is one.  Strict positivity persists on the finite
alphabet for small \(|t|\), even at words of negative \(Q\)-weight.
Since \(\E_0[Z_LY_i]=1\) and all third moments vanish,
\[
   \E_t Y=t\mathbf1,\qquad
   \E_t YY^\top=(1-t^2)R+t^2\mathbf1\mathbf1^\top .
\]
This gives the desired covariance.  Summing the derivative at
zero over all completions of a prefix shows that its score is
\(\E_0[Z_L\mid Y_{1:k}]=Z_k\).
The prefix information is thus \(\nu_k\) at zero and continuous
there.  All these bounds hold on a common neighborhood since
there are finitely many prefixes.  The separation proof from
\eqref{eq:information} onward now applies, with deterministic
endpoint laws as before.
\end{proof}

\paragraph{Decaying correlation.}
Let \(R_{i\ell}=\prod_{u=i}^{\ell-1}r_u\) for \(i<\ell\) and
\(0\le r_u<1\), the decaying-product model considered in
\cite{preisser2014}.  The linear predictor of \(Y_{k+1}\) from
\(Y_{1:k}\) uses just \(r_kY_k\).
The triangular map from the coordinates to \(Y_1\) and
\(Y_{u+1}-r_uY_u\) diagonalizes the covariance by congruence,
with diagonal entries \(1\) and \(1-r_u^2\), by the product
formula.  This also verifies positive definiteness.

Writing \(D\) for this change of variables on the first \(k\)
coordinates, \(R_k^{-1}=D^\top(DR_kD^\top)^{-1}D\) gives
\begin{equation}\label{eq:decay}
 Z_k=Y_1+\sum_{u=1}^{k-1}\frac{Y_{u+1}-r_uY_u}{1+r_u},
 \qquad
 \nu_k=1+\sum_{u=1}^{k-1}\frac{1-r_u}{1+r_u}.
\end{equation}
This precision formula occurs in the optimal design literature
for a Gaussian trend. See Kise\v{l}\'ak and Stehl\'ik
\cite[\S2]{kiselak2008} on the recursion and Baran and
Stehl\'ik \cite[eq.~(2.1)]{baran2015} on the sum.
All coefficients in \(Z_k\) are nonnegative.  An interior
coefficient is \(1/(1+r_{u-1})-r_u/(1+r_u)>0\).
At constant \(r_u=r\), this recovers the autoregressive
effective sample size in \cite[Table~1]{faes2009}.
The distinction from a common intraclass correlation matters.
With \(r=1/2\) the effective count reaches two after four readings,
so half coverage allows exact agreement at four.
Under a common pairwise correlation \(1/2\), no finite count
guarantees agreement at half coverage.

%% file: related.tex
\section{Related work}

\paragraph{Sampling designs.}
Chen, Valiant and Valiant \cite[Definition~1]{chen2020} let the
sample and target sets be drawn jointly.  Their semilinear estimators
choose weights from the draw and apply them to the observed values.
Brown-Cohen \cite[Definitions 1.1 and 1.4]{browncohen2021} studies the
worst-case error in the same setting.  For unbiased estimation of a
finite-population total, Aronow and Lopatto
\cite[Theorems 1--2]{aronow2026} give an inclusion-probability lower
bound and characterize when it is attained.  Karwa and Airoldi
\cite[Theorem~4.1.2 and Corollary~4.1.3]{karwa2026} assign independent
signs to disjoint groups of potential outcomes to obtain separate
bounds for unrestricted and design-unbiased estimators of fixed
linear targets.  We allow bias and let the target depend on the draw.
We ask how the minimax risk changes when the same design returns
independent readings of the selected coordinates.

Saklad \cite{sakladweights} studies the loss
from restricting either experiment to linear estimators.  It also
solves two design problems for the mean of \(N\ge2\) sites.
Let \(1\le m\le N\) and \(k\ge1\) be integers.  With an upper
bound \(m\) on the expected number of distinct sites, a uniform
sample of \(m\) sites without replacement is minimax for exact data.
With independent noisy readings and a second bound \(mk\) on the
expected number of readings, taking \(k\) readings at each of those
sites is minimax.  Both procedures use the sample average with
shrinkage calibrated to the larger of the two variance terms,
including the case of no shrinkage for an exact census.
Here we compare the two experiments on the same design and prescribe
the count probabilities by mixing several sampling fractions.

\paragraph{Sampling and response variation.}
The separation of sampling variance and response variance is classical.
Cochran \cite[Theorem~11.1 and \S13.10, (13.38)--(13.40)]{cochran1977}
gives the two-stage calculation for linear estimates and the
simple-random-sampling formula with measurement error, including the
binary model of Hansen, Hurwitz and Bershad \cite{hansen1961}.
For independent generations on a sampled prompt, Miller
\cite[\S3.1]{miller2024} shows how averaging reduces the conditional
variance while leaving heterogeneity across prompts.  Wu, Nair and
Cand\`es \cite[Theorem~3.1]{wu2026} study inference on a fixed benchmark
under adaptive question selection.
Cheng et al.\ \cite[Theorems 3--4]{cheng2026} compare widths of
confidence intervals under a budget for covering tasks and repeating
runs.  Fitas \cite[Theorem~1]{fitas2026} gives a variance cost for
balancing the orders in which a question's options are displayed to
the models under comparison.  We fix the sampling law in advance and
compare squared risks
with and without measurement error.
In information-based complexity, Plaskota
\cite[proof of Theorem~3, p.~428]{plaskota1996} uses repeated
Gaussian readings to reduce the noise passed to a recovery algorithm.
From the standpoint of comparison of experiments
\cite{blackwell1953,lecam1964}, exact site observations strictly
dominate finitely many binary readings at any individual site.
The upper bound \(R_{\rep}\le C R_{\ex}\) and equality at \(C=1\)
therefore go beyond sitewise Blackwell sufficiency.  They depend
jointly on the random design and the linearity of the target.

\paragraph{Classical minimax rules.}
For a simple random sample of bounded values, the affine minimax rule
goes back to Hodges and Lehmann \cite{hodges1982}.  See also Rinott
\cite[Proposition~17]{rinott2009} and the account in
\cite[pp.~4--5]{sudijono2026}.  For the binomial parameter we use the
rule published by Hodges and Lehmann \cite[\S5]{hodges1950}.
Wald \cite[p.~142, Example~I and footnote~11]{wald1950} credits
Herman Rubin with the earlier discovery.
The distinction between fixed and random sample sizes matters here.
He \cite[\S2]{he1990} and Amrhein \cite{amrhein1995} show in related
multinomial and hypergeometric problems how using the fixed-size optimal
rule at the realized sample size can forfeit optimality.
He \cite[Theorem~2.1]{he1995} also treats minimax estimation of
domain totals when the number of observations falling in a given
subpopulation is random.
Tao \cite[Theorem~4.1]{tao2026} studies outcome feedback and minimax
estimation of a common mean under a contact budget.
The random-count calculation in Lemma~\ref{lem:signs} applies because
the count here is independent of that mean.

\paragraph{Endpoints and independent samples.}
Schlag \cite[Proposition~1 and Corollary~1]{schlag2007} develops the
reduction from bounded observations to binary ones by independent
randomization and averaging under convex loss.  In randomized
experiments, Hull \cite[proof of Theorem~1, Step~3]{hull2026} and
Sudijono, Dobriban and Tchetgen Tchetgen
\cite[proof of Theorem~2.3]{sudijono2026} use independent Bernoulli
interpolation to extend exact-observation rules from the endpoints.

Averaging a function over all choices of one reading per coordinate is
the product-form estimator of Kuntz, Crucinio and Johansen
\cite[Theorem~1, (8), and \S4, pp.~19--20]{kuntz2022}.  They give the
variance formula, including the modification for unequal sample sizes,
and trace it to multisample \(U\)-statistics
\cite{hoeffding1948,korolyuk1994}.  See also the analysis of variance
decomposition of Efron and Stein \cite[\S2]{efron1981}, the historical
account in Owen \cite[\S2]{owen2013}, and O'Donnell
\cite[Chapter~8, especially Definitions 8.39--8.40]{odonnell2014}
for product measures and biased signs.  The key
comparison here concerns the first-order terms.  A linear target has
no higher-order terms, so only the first-order terms can offset the
estimator's fluctuations when exact values are observed.

%% file: formal-scope.tex
\paragraph{Formal scope.}
The Lean~4 development with Mathlib compares attainable risk bounds.
It treats whole records for scalar estimates and proves the transfer
for unequal counts, vector targets and draw-dependent positive
semidefinite loss.  It gives a continuous rule for independent
readings of second moment at most one.  At factor one the exact
and repeated bounds coincide for both linear and unrestricted
estimation, with continuous rules sufficient on the repeated side.
The formal proofs cover both shrinkage guarantees, the random-count
lower bound by differentiation, and the finite design with prescribed
frequencies.  Taking infima and including intermediate classes of
reading laws are deductions in the text.

With a common bound on within-site covariance, the checked
upper theorem allows counts to vary by site and draw.  The
universal equivalence already holds for population means with one
active count per draw.  The formalization constructs a single exchangeable law on finite
sign sequences with the required means, pair covariances and
information at every prefix.  It gives the finite separation for
each violating profile against arbitrary statistics of the
observed prefixes.  For ordered readings the checked transfer allows
either covariance hypothesis of Proposition~\ref{prop:matrix}.
Lean proves the ordered shrinkage bound \eqref{eq:strict}.
The population-size bound \eqref{eq:strictN} then follows by the
same choice of \(M\) as in Corollary~\ref{cor:strict}.
Both sharpness constructions and the two universal equivalences
are formalized, including the joint ternary law and the strict
bound used for signs.  The formal proof controls the information
of the innovations, which suffices since the statistic may use
only their causal readout.  The proof for decaying products
includes the sum in \eqref{eq:decay} and the half-coverage
threshold of four readings.

For a language model, take distinct fixed prompts as sites and score
independently sampled answers in \([-1,1]\).  The upper bound applies
to the resulting scores.  For \(R_{\ex}\le R_{\rep}\), it suffices
to include all unknown assignments of signs to prompts, each giving
every answer to a prompt the same score.  The same rule, given only
the design draw and observed scores, must meet its risk bound for
every assignment, so \eqref{eq:vertex} applies.  Uniformity over all
bounded scoring functions includes these assignments.  A single
fixed scoring function and checkpoint need not provide them.  The
argument using only these assignments is a deduction in the text.

A related Lean development by Liew \cite{liew2026} gives the
orthogonal expansion for independent bits with a common bias strictly
between zero and one.  Here the products are centered without
normalization so that different site means, deterministic endpoints
and general square-integrable readings fit the same calculation.

For the triangular factor we use Bentkamp's LDL decomposition
in Mathlib \cite{bentkamp}.  An independent Lean formalization
\cite{ethanxli} treats Aitken's theorem with a prescribed
whitening map.  The variance comparison here works directly with
the leading blocks of the covariance bound.